\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The value of the past in causal attention},
pdfsubject={One sum measures predictive gain and another bounds learning cost}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\cF}{\mathcal F}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}

\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}

\newcommand{\ED}{\mathcal D}

\newcommand{\pr}{\mathbb P}
\newcommand{\sig}{\sigma}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries The value of the past in causal attention\par}
\vspace{.55em}
{\large Predictive gain and the cost of learning obey different sums\par}
\vspace{.5em}
{\small 1 January 2027}
\par\medskip{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}
\end{center}

\begin{abstract}
How much can a network gain from the past beyond a fixed suffix? On a stationary binary renewal source we determine the expected log-likelihood advantage of the best causal attention stack chosen in hindsight. With a common deterministic, monotone prior on lag and comparable weights on the present and previous positions, the answer is of order the sum of the largest prior weights, one per row. This holds for arbitrary width and depth with bounded total residual step. One bounded head attains this order. A different quantity, the sum of the squares of \emph{all} prior weights, upper bounds up to a constant the expected regret of a single online predictor against the entire class. For power-law priors with exponent in $(0,1]$ this cost is of strictly smaller order than the gain. A compressed implementation uses polylogarithmically many real registers. The analysis separates the useful signal in a diffuse history from fluctuations in estimating a competitor.
\end{abstract}

\section{Two costs of reading old observations}
At time $t$ a causal reader sees a short state $s_t$ and all earlier states. A reference predictor knows the true conditional law of the next bit given $s_t$ alone. The reader can use the entire history, and we can even choose its parameters after seeing all the answers. How much does the history buy? How much of that improvement can an online learner recover without those parameters?

Write $W_{ti}=w_t(t-i)$ for a deterministic causal averaging matrix, $1\le i\le t\le n$. Each row is a probability vector, nonincreasing in lag. Set
\begin{equation}\label{eq:sums}
 S_n=\sum_{t=1}^n w_t(0),\qquad
 V_n=\sum_{t=1}^n\sum_{i\le t}W_{ti}^2 .
\end{equation}
Thus $\sum_{t\le n}1/t\le V_n\le S_n\le n$. These are weights \emph{before} adjusting for content. On one fixed family of mixing sources our results give
\[
 \underbrace{\text{gain over the suffix oracle}}_{\text{best network in hindsight}}
   =\Theta(S_n),\qquad
 \underbrace{\text{expected regret against that network}}_{\text{one online rule}}
   \le O(V_n).
\]
The second assertion is an upper bound. A learner outside the class can even outperform its benchmark.

For a concrete example take $w_t(j)\propto(1+j)^{-\alpha}$. At $\alpha=1/2$ the gain is of order $\sqrt n$ and regret is at most of order $(\log n)^2$. At exponent one the two scales are $n/\log n$ and $n/\log^2 n$. A summable profile with $\alpha>1$ can give linear gain. The residual budget, state and process are unchanged across this transition. Table~\ref{tab:rates} gives the other exponents.

\smallhead{Where the two sums come from.}
An event just outside the suffix may shift the entire earlier renewal history. The expected change in an averaged bit can be linear in the weight of the first old position, even for uniform weights. The variance of the same average is governed by the squared weights. For the upper bound there is a complication. A network selected in hindsight can choose a different direction of dependence for every realized path. We reduce this choice to finitely many centered correlations and a single time average acting on an unknown vector of bounded energy. The transpose of the time average then controls the benefit of choosing that vector retrospectively. The same reduction gives features for the online rule.

\smallhead{Connections.}
Logarithmic position biases appear in KERPLE \cite{kerple}. The transition in the attention mass assigned to a fixed window, including dilution near exponent one, has been studied in \cite{lian}. Expressivity limits for bounded attention \cite{hahn}, limiting behavior \cite{blumer}, and the predictive states of renewal processes \cite{renewal} precede our work. The object here is the size of a likelihood advantage, including regimes in which its value per token vanishes. A window-mass statement by itself gives neither the uniform upper bound over hindsight models nor the matching lower bound.

Earlier work on online logistic prediction includes lag-envelope models with exogenous inputs \cite{lag}. We extend the homogeneous-state reduction and projected online regression of a companion manuscript \cite{stable} from uniform prefixes to general monotone rows. The uniform case is $\alpha=0$, where $S_n$ and $V_n$ both have logarithmic order. In that case the two estimates alone give no separation. For $0<\alpha\le1$ the ratio $V_n/S_n$ tends to zero. The new statistical comparison is against a known suffix law on a single dependent sequence. We use established ideas from second-order online regression \cite{luo,cal}, time kernels \cite{jac} and positive exponential approximations \cite{exp}.

\section{Experiment and results}
All logs are natural. Fix integers $d\ge1,p\ge2$ and $0<l<h<1$. In a stationary binary renewal process let $A_t$ be the number of zeros since the most recent one, including the present bit if zero. The hazard is
\[
 \pr(X_{t+1}=1\mid X_{\le t})=
 \begin{cases}h & A_t\equiv d\pmod p,\\ l&\text{otherwise}.\end{cases}
\]
We use $\pr$ for probability. The observed state is $s_t=(X_{t-d+1},\ldots,X_t)$ and the label is $Y_t=X_{t+1}$. At the first prediction the complete initial suffix is supplied. A reader has no source rows before row one. The reference law is Bernoulli with mean $p_s=\pr(Y_t=1\mid s_t=s)$, and $\pi$ denotes the state law. All states have positive probability. The phase $A_t\bmod p$ resets on a one, and advances on a zero. The resulting chain has a unique stationary law. In a coupling driven by common uniform numbers, a draw below $l$ forces agreement of the phases. At most $d$ steps later the suffix also agrees.

\smallhead{Readers.}
A row begins at a lookup $z_t^0=e_{s_t}$. At a layer update
\begin{align}
 H_t&=\frac{\sum_{i\le t} W_{ti}\exp(z_t^\T Q z_i)D z_i}
             {\sum_{i\le t} W_{ti}\exp(z_t^\T Q z_i)},\nonumber\\
 z_t^+&=z_t+u\tanh(Bz_t+CH_t+b),\qquad u\ge0.
 \label{eq:layer}
\end{align}
A final affine functional gives a logit $a_t^f$ and hence a Bernoulli law. Parameters are shared across positions and may vary by layer. Lookups and biases have bounded sup norm. The sum of absolute entries of $Q$, the maximum absolute row sums of all other maps, and the total step size $\sum u$ have fixed bounds. Every finite width and depth is allowed. There is no free position input. The same $W$ is fixed before observing the process and used throughout. The attention probabilities themselves depend on the states.

Write $\ell_y(a)=ya-\log(1+e^a)$ for Bernoulli log likelihood and $\theta_s=\log(p_s/(1-p_s))$. Set
\[
 G_n(W)=\E\sup_f\sum_{t\le n}
   [\ell_{Y_t}(a_t^f)-\ell_{Y_t}(\theta_{s_t})] .
\]
The supremum is inside the expectation. Readers are finite-parameter continuous models at each size, so one can take countable dense parameter subsets.

\begin{theorem}[Value of history]\label{th:gain}
For any such monotone $W$, $G_n(W)\le C S_n$. If
\begin{equation}\label{eq:old}
 \sum_{t=2}^n w_t(1)\ge \kappa S_n-C_0
\end{equation}
for some fixed $\kappa>0,C_0<\infty$, and the parameter bounds permit the construction in Section~\ref{sec:lower}, then $G_n(W)\ge c S_n-C'$. One fixed one-layer reader gives this lower bound. The constants can depend on the source, the bounds and, for the lower bound, $\kappa,C_0$, but are uniform in $n$ and $W$.
\end{theorem}

\begin{theorem}[Online competition]\label{th:online}
Given the prior rows and reader bounds, one online predictor with logits $\hat a_t$ satisfies on every input and label path, for every distribution $\rho$ on the states,
\begin{align}
 \sup_f\sum_{t\le n} [\ell_{Y_t}(a_t^f)-\ell_{Y_t}(\hat a_t)]
  &\le C(V_n+\ED_n(\rho)),\label{eq:comp}\\
 q_t&=\sum_{i\le t}W_{ti}\,\mathbf e_{s_i},\qquad
 \ED_n(\rho)=\sum_{t\le n}\nm{q_t-\rho}_2^2 .\nonumber
\end{align}
Here $\mathbf e_s$ denotes a standard basis vector. On the renewal source the expected right side with $\rho=\pi$ is $O(V_n)$. For power-law rows with a fixed known exponent $\alpha\ge0$ and horizon $n$, \eqref{eq:comp} is achievable in one pass with $O(\log^4(2n))$ real registers and arithmetic operations per step, given precomputed constants. The predictor needs neither the source law nor the fitted network.
\end{theorem}

\begin{table}[ht]
\centering\small
\caption{Orders for a fixed exponent. The final column is the scale of the regret upper bound.}\label{tab:rates}
\begin{tabular}{@{}lll@{}}
\toprule
Lag exponent & $S_n$ and $G_n$ & $V_n$\\
\midrule
$\alpha=0$ & $\log n$ & $\log n$\\
$0<\alpha<1/2$ & $n^\alpha$ & $\log n$\\
$\alpha=1/2$ & $\sqrt n$ & $(\log n)^2$\\
$1/2<\alpha<1$ & $n^\alpha$ & $n^{2\alpha-1}$\\
$\alpha=1$ & $n/\log n$ & $n/(\log n)^2$\\
$\alpha>1$ & $n$ & $n$\\
\bottomrule
\end{tabular}
\end{table}
Indeed let $K_t(\alpha)=\sum_{j=1}^t j^{-\alpha}$. The contributions of row $t$ are $1/K_t(\alpha)$ and $K_t(2\alpha)/K_t(\alpha)^2$, respectively. Integral comparison gives Table~\ref{tab:rates}. Condition \eqref{eq:old} holds with $\kappa=2^{-\alpha}$ and $C_0=1$. Theorem~\ref{th:online} thus recovers in expectation at least $G_n-o(S_n)$ of the advantage for $0<\alpha\le1$. This is a one-sided comparison. The upper bound in Theorem~\ref{th:gain} constrains the readers, and need not constrain the online rule.

\smallhead{Why require old mass?}
Take $W=I$. Every layer is then a state table and the expected hindsight advantage is $O(1)$ by the finite-state estimate below, although $S_n=n$. The dependence on older rows is essential.

\section{A deterministic decomposition}
All hidden and kernel vectors use sup norms. Write $\|v\|_{\ell^2}$ for the Euclidean norm of a list of vector norms. Use a maximum over the finitely many states in any array of hidden vectors. Constants can absorb norm conversions on the fixed input and output spaces.

\begin{lemma}[Monotone averages]\label{lem:mon}
For every $W$ under consideration, $\nm{Wv}_{\ell^2}\le\sqrt8\,\nm v_{\ell^2}$.
\end{lemma}
\begin{proof}
Each row is a mixture of uniform averages over suffixes ending at $t$. Use mixing weights $j(w_t(j-1)-w_t(j))$ for lengths $1\le j\le t$, taking $w_t(t)=0$. Thus it suffices to bound the largest suffix average $Mv(t)$ for nonnegative scalars. At level $u>0$, discard values at most $u/2$. Each exceeding endpoint has a suffix whose remaining sum exceeds $u/2$ times its length. Take the rightmost such endpoint, keep its suffix, remove all endpoints it covers and repeat. The disjoint selected intervals cover all exceeding endpoints. Their total length is at most $(2/u)\sum_{v_i>u/2}v_i$. Integrating the endpoint count against $2u\,du$ proves the estimate.
\end{proof}

Write a layer as $z_t^+=z_t+u\Phi(z_t,J_t)$ with
\[
 F(z,v)=\exp(z^\T Qv)(1,Dv),\qquad J_t=\sum_i W_{ti} F(z_t,z_i).
\]
For $J=(a,b')$ put $\Phi(z,J)=\tanh(Bz+C b'/a+b)$. The hidden box is bounded by the lookup bound plus total step. On this box scores, kernels and their first two derivatives have uniform bounds in the indicated norms by the matrix assumptions. The denominator has a fixed positive lower bound, also on segments between two such aggregate vectors. The same regularity holds for $\Phi$.

\begin{lemma}[Keeping the source average intact]\label{lem:split}
For each reader and each $\rho$, writing $x_t=q_t-\rho$ and $s=s_t$, the logit admits a representation
\begin{equation}\label{eq:form}
 a_t^f=a_s+L_s x_t+(Wb_s)_t+r_{t,s}.
\end{equation}
Here $a_s,L_s$ and each $b_{i,s}$ are uniformly bounded, and
\[
 \sum_s\left(\nm{b_s}_2^2+\nm{r_{\cdot,s}}_1\right)
 +\sum_t|a_t^f-a_{s_t}|^2\le C\ED_n(\rho).
\]
Constants are independent of depth, width and the prior. The coefficients and sequences can depend on the path. The $a_s$ are homogeneous logits, distinct from the actual row logits.
\end{lemma}

\begin{proof}
Start a hypothetical query at each $e_s$ at every row $t$, using the actual sources including row $t$ in each layer. At $s=s_t$ it is the actual query. Compare it to a homogeneous table $\bar z_s$ starting at the same lookup and updated with $\bar J_s=\sum_c\rho_c F(\bar z_s,\bar z_c)$. Suppress layer indices and put $v_{t,s}=z_{t,s}-\bar z_s$, $e_t'=\max_s\nm{v_{t,s}}$ and $D_t=\nm{x_t}_2$. With $J_{t,s}$ formed at that query,
\[
 \max_s\nm{J_{t,s}-\bar J_s}\le C(e_t'+D_t+(We')_t).
\]
Thus $\nm{(e')^+}_2\le(1+Cu)\nm{e'}_2+Cu\nm D_2$ by Lemma~\ref{lem:mon}. Starting at zero and using the total step bound yields $\nm{e'}_2\le C\nm D_2$ throughout. The final affine output gives the asserted logit energy estimate.

Expand the query only. Put $b^F_{i,s}=F(\bar z_s,z_{i,s_i})-F(\bar z_s,\bar z_{s_i})$. Then
\begin{align*}
 J_{t,s}-\bar J_s &=
 \sum_c x_{t,c}F(\bar z_s,\bar z_c)
 +\Big(\sum_c\rho_c\partial_1F(\bar z_s,\bar z_c)\Big)v_{t,s}
 +(Wb_s^F)_t+\epsilon_{t,s},\\
 \nm{\epsilon_{t,s}} &\le C e_t'(e_t'+D_t+(We')_t).
\end{align*}
Indeed the derivative at the homogeneous query averaged over actual sources differs from the displayed derivative by $O(D_t+(We')_t)$. The term $b^F$ is exact and bounded by $Ce_i'$. Expanding $\Phi$ at $(\bar z_s,\bar J_s)$ therefore gives
\[
 v^+_{t,s}=(I+u A_s)v_{t,s}+u B_s'x_t+u C_s'(Wb^F_s)_t+u\epsilon'_{t,s}
\]
with uniformly bounded linear operators and $\nm{\epsilon'_{t,s}}\le C(e_t'+D_t+(We')_t)^2$. Hence the array $\epsilon'$ has $\ell^1$ norm at most $C\ED_n$.

Represent $v$ as a linear term in $x_t$, an average $Wb_s^z$ and a remainder. Each starts at zero. The time-independent factor $I+uA_s$ multiplies all three coefficients, commuting with $W$. The added terms in their recursions are $uB_s'$, $u C_s'b_{i,s}^F$ and $u\epsilon'_{t,s}$. Iteration gives respective bounds $O(1)$ in operator norm, $O(\sqrt{\ED_n})$ in $\ell^2$, and $O(\ED_n)$ in $\ell^1$. The source coefficient also stays bounded pointwise by the bounded state box and total step. Apply the final affine functional. Keeping the whole source motion inside $W$ avoids needing a uniform $\ell^1$ bound for that operator.
\end{proof}
\section{A uniform upper bound on retrospective gain}
Use $\rho=\pi$. Define centered state and label variables
\[
 d_t^c=\ind_{\{s_t=c\}}-\pi_c,\quad
 R_t^s=\ind_{\{s_t=s\}}(Y_t-p_s),\quad x_t^c=(Wd^c)_t.
\]
For these bounded, centered variables, correlations decay geometrically by the common-reset coupling of Section~2. More precisely, for $Z_t=d_t^c$ or $R_t^s$, with $\cF_i$ the history of bits through $i$ on the stationary extension, we have
\[
 \nm{\E[Z_t\mid\cF_{t+1-j}]}_\infty\le C\lambda^j,\qquad j\ge0,\quad 0<\lambda<1.
\]
Couple the actual history and an independent stationary start at $t+1-j$ using common new draws. Failure to couple the entire required block costs at most $(1-l)^{(j-d-1)_+}$ in probability. In particular each covariance matrix on $[n]$ has bounded absolute row sums and bounded operator norm. This proves
\begin{equation}\label{eq:quad}
 \E\ED_n(\pi)\le CV_n,\qquad
 \E\nm{W^\T R^s}_2^2\le CV_n,\qquad
 \E\left(\sum_t R_t^s\right)^2\le C n .
\end{equation}
The first two follow by taking traces against $W^\T W$ and $WW^\T$, respectively.

\begin{lemma}[A centered direct term]\label{lem:direct}
For each $s,c$ one has $\E|\sum_t R_t^s x_t^c|\le C(S_n+\sqrt{V_n})$.
\end{lemma}
\begin{proof}
Write $R_t^s=\sum_{j\ge0}\xi_{t,j}$ where
\[
 \xi_{t,j}=\E[R_t^s\mid\cF_{t+1-j}]-\E[R_t^s\mid\cF_{t-j}].
\]
These terms are bounded by $C\lambda^j$. For fixed $j$ truncate $x_t^c$ to its sum over $i\le t-j$, calling it $x_{t,j}^c$. This is measurable at $t-j$ and differs from $x_t^c$ by at most $j w_t(0)$. The products $\xi_{t,j}x_{t,j}^c$ are martingale differences in $t$ for this fixed $j$. By the covariance norm bound for $d^c$, $\sum_t\E(x_{t,j}^c)^2\le C V_n$. Orthogonality therefore bounds the expected absolute sum by $C\lambda^j\sqrt{V_n}$. The cost of restoring the omitted terms is at most $C\lambda^j j S_n$. Sum over $j$.
\end{proof}

\begin{proof}[Upper bound of Theorem~\ref{th:gain}]
Logits lie in a fixed bounded interval including all $\theta_s$, on which the Bernoulli log likelihood has strictly negative second derivative bounded away from zero. Write $u_s=a_s-\theta_s$ and $\delta_t=a_t^f-a_{s_t}$. Taylor's inequality and $(u+\delta)^2\ge u^2/2-\delta^2$ give an upper bound for the gain by
\begin{equation}\label{eq:upper}
 \sum_s\left[u_s\sum_tR_t^s-c_1N_su_s^2\right]
 +\sum_t(Y_t-p_{s_t})\delta_t+C\ED_n(\pi)
\end{equation}
with $N_s$ the visit count. For $N_s\ge n\pi_s/2$ optimize the quadratic to bound the bracket by $C_s(\sum_t R_t^s)^2/n$. On the complementary event the bracket is at most $Cn$ by boundedness, and that event has probability $O_s(1/n)$ by the covariance bound for the visit count. Thus the first part contributes $O(1)$ in expectation even after optimization. This also proves the state-table bound.

For the second part insert \eqref{eq:form}. The direct terms are controlled by the sum of absolute correlations in Lemma~\ref{lem:direct} since the number of states is fixed and the coefficients bounded. The remainder costs $C\ED_n$. For the unknown averaged source motion use
\[
 \left|\sum_t R_t^s (W b_s)_t\right|
 \le C\nm{W^\T R^s}_2\sqrt{\ED_n(\pi)} .
\]
This holds simultaneously for all choices of the path-dependent $b_s$. Its expectation is at most $CV_n$ by \eqref{eq:quad}. Taking the supremum before expectation in \eqref{eq:upper} is now valid since the upper estimates are common to all readers. Use $1\le V_n\le S_n$.
\end{proof}
\section{One head captures the gain}\label{sec:lower}
\begin{proof}[Lower bound of Theorem~\ref{th:gain}]
Let $\mu=\E X_t$ and define
\[
 F_t=\sum_{j=0}^{t-1}w_t(j)(X_{t-j-d+1}-\mu),\qquad
 a_t=\theta_{s_t}+\epsilon\tanh(F_t).
\]
The source bit is the \emph{oldest} in each observed suffix. Thus the first previous row exposes the first bit outside the query suffix. A width-three lookup stores the suffix log odds, this centered bit and a zero. Take $Q=0$, write the hyperbolic tangent of the average of the second coordinate into the third with a unit residual step, and read the first plus $\epsilon$ times the third. All parameters are bounded independently of $W,n$.

Whenever the suffix contains a one it determines the full next-bit law. The conditional linear gain then vanishes in expectation. On the all-zero suffix, equivalently $A_t\ge d$, write
\[
 A_t=d+pJ+R,\qquad J\ge0,\qquad 0\le R<p .
\]
In stationarity the mass at age $a$ is the mass at zero times the product of the first $a$ survival probabilities. This follows from the balance equations for ages. Periodicity makes $J$ and $R$ independent conditional on this suffix, with positive probability for $J=0$ and each residue. The high hazard occurs exactly at $R=0$.

Couple histories with $R=0$ and $R=r>0$ by keeping $J$ and all inter-event gaps before the latest one identical. This is valid because, conditional on a renewal at a specified time, the preceding gaps have their ordinary independent gap law, unaffected by survival after the renewal. For example, the stationary probability of a prescribed list of preceding gaps and the terminal age is the renewal intensity times the product of their gap probabilities times the terminal survival probability. This proves the claimed conditional factorization.

Extend $w_t(j)$ by zero for $j\ge t$. Every previous event in the second history moves $r$ steps farther into the past. Hence the first history gives a weakly larger $F_t$ by monotonicity. When $J=0$, the most recent event occurs at lag one in the list of oldest bits in the first history. For each $a\ge0$ the probability of a renewal $a$ steps before that event is at least $l$. Indeed the backward gap process starts with a renewal at zero, has the same gap law, and at any later step its conditional hazard is at least $l$. The expected difference of the centered averages given $J=0$ is therefore at least
\[
 l\sum_{a\ge0}[w_t(1+a)-w_t(1+a+r)]
 =l\sum_{j=1}^r w_t(j)\ge l w_t(1).
\]
The centering constants cancel. This uses the finite left endpoint as well as the local decay of the weights. Looking only at the latest event would give no useful bound for uniform weights.

The derivative of $\tanh$ is bounded below on $[-1,1]$. Thus the same difference estimate holds up to a fixed positive factor after applying $\tanh$ and averaging over $J$. Multiply by the all-zero probability, the hazard difference $h-l$, and the two conditional probabilities of $R=0$ and $R>0$. The conditional covariance formula gives for $t\ge2$
\[
 \E[(Y_t-p_{s_t})\tanh(F_t)]\ge c_2 w_t(1).
\]
At $t=1$ the linear term has mean zero. By geometric covariance decay,
$\sum_t\E\tanh^2(F_t)\le\sum_t\E F_t^2\le C V_n$. The second derivative of the Bernoulli log normalizer is at most $1/4$. Summing the log gains gives the lower bound
\[
 \epsilon c_2(\kappa S_n-C_0)-C\epsilon^2 V_n .
\]
Use $V_n\le S_n$ and choose a sufficiently small fixed positive $\epsilon$.
\end{proof}

\smallhead{Consequence for representation.}
The ambiguous suffix has positive probability and two different possible hazard values. Hence the suffix predictor's conditional entropy gap from the true phase predictor is positive by strict concavity. Supplying the age modulo $p$ as a state allows a fixed lookup to earn a linear gain. For $S_n=o(n)$ the entire bounded reader class working from the suffix alone earns sublinear gain, even in hindsight. A finite counter is already a sufficient representation for this source \cite{renewal}. The quantitative obstruction is to extracting its value from the given averages.
\subsection{A single layer with unbounded scores}
For a single layer the upper bound $G_n(W)\le C S_n$ holds even if the bound on $Q$ is removed altogether. To see this, for each query state $s$ divide the exponentiated scores by their maximum over source states. The resulting coefficients $k_c$ belong to $[0,1]$ and at least one is one. The head at histogram $q$ is
\[
 \frac{\sum_c k_c q_c D e_c}{\sum_c k_c q_c}.
\]
On $\|q-\pi\|_\infty\le\min_c\pi_c/2$ the denominator is uniformly bounded below by $\min_c\pi_c/2$. First and second derivatives of the resulting logit with respect to the histogram are therefore uniformly bounded, independently of the scores. Outside this neighborhood the logit is bounded by the original value and readout budgets. The Taylor expansion about $\pi$ consequently has a remainder bounded by $C\|q-\pi\|_2^2$ everywhere on the simplex. This is \eqref{eq:form} with $b_s=0$, so the upper proof applies. In particular increasing the temperature alone cannot yield linear gain in this one-layer model when $S_n=o(n)$. The finite state alphabet and its positive masses matter here. Later layers can distinguish source rows having the same state.

\section{An online predictor}
Use a separate learner for every state. At time $t$ use in the current state the column
\[
 v_t=(1,q_t^\T,W_{t1},\ldots,W_{tn})^\T
\]
with unobserved future coordinates set to zero. These are features of the observed inputs alone. From Lemma~\ref{lem:split}, the comparator logit up to $r_{t,s}$ is a linear form $\beta_s^\T v_t$ with
\[
 \sum_s\nm{\beta_s}_2^2\le C(1+\ED_n(\rho)),\qquad
 |\beta_s^\T v_t|\le R
\]
for a fixed $R$ known from the bounds. Centering $q_t$ by $\rho$ changes only the intercept. No choice of $\rho$ enters the learner.

\subsection{Projection and curvature}
Initialize a positive definite matrix $A=I$ and a column $c=0$ per state. Suppress time, and in the active state let
\[
 u=A^{-1}v,\qquad b=v^\T u,\qquad
 z=\operatorname{clip}_{[-R,R]}(c^\T v),\qquad
 c'=c+(z-c^\T v)u/b .
\]
Forecast the logistic probability $\sig(z)=1/(1+e^{-z})$. After observing $y$ set $g=\sig(z)-y$ and update
\[
 A^+=A+\gamma vv^\T,\qquad c^+=c'-gu/(1+\gamma b),
\]
where $\gamma>0$ is at most the minimum of $\sig(z)(1-\sig(z))$ on the interval.

\begin{proof}[Proof of \eqref{eq:comp}]
The correction to $c'$ is the metric projection onto $|c^\T v|\le R$ in squared norm $\nm{x}_A^2=x^\T Ax$, since the minimum metric cost of a prescribed prediction shift is achieved along $A^{-1}v$. It cannot increase distance to a feasible comparator $\beta$. Writing $z_*=\beta^\T v$, curvature and the update give
\begin{align*}
 2[\ell_y(z_*)-\ell_y(z)]&\le 2g(z-z_*)-\gamma(z-z_*)^2\\
 &\le \nm{c-\beta}_A^2-\nm{c^+-\beta}_{A^+}^2+\frac{g^2 b}{1+\gamma b}.
\end{align*}
Here $(A^+)^{-1}v=u/(1+\gamma b)$. The last term is at most $\gamma^{-1}\log(1+\gamma b)$, which telescopes as a log determinant increment by the determinant lemma.

Partition each final metric between the intercept and histogram coordinates on one side and all time coordinates on the other. By the Schur complement its determinant is at most the product of the principal determinants. The first contributes $O(\log(2n))$ to the log determinant by fixed dimension and bounded rows. On the time block use $\log\det(I+M)\le\tr M$ for $M$ positive semidefinite. Summing over states gives at most $\gamma V_n$ for these blocks. Add the initial squared costs and $\sum_t|r_{t,s_t}|$ for the Lipschitz log likelihood. Since $V_n\ge\sum_t1/t$, this proves \eqref{eq:comp}. The expected bound follows by \eqref{eq:quad}.
\end{proof}

\subsection{What the time coordinates cost}
Consider a separate online game with arbitrary binary labels and comparator logits $(Wb)_t$ for $b\in[-1,1]^n$. Its minimax regret is at least $cV_n$. Indeed, draw independent fair signs $Z_t=2Y_t-1$. Every predictor has expected loss at least $n\log 2$. Set $v=W^\T Z$ and take $b_i=\lambda\operatorname{clip}_{[-1,1]}(v_i)$ with a small fixed $\lambda>0$. If $s_i^2=\sum_t W_{ti}^2$, the bounded operator norm of the monotone averaging matrix gives $s_i\le C$. The fourth moment of $v_i$ is at most $3s_i^4$, hence $\Pr(|v_i|\ge s_i/\sqrt2)\ge1/12$ by the second-moment inequality for $v_i^2$. Thus $\E[v_i\operatorname{clip}_{[-1,1]}(v_i)]\ge c_0 s_i^2$ and $\E\|b\|_2^2\le\lambda^2V_n$. The log likelihood gain over the fair law is at least
\[
 \tfrac12 v^\T b-\tfrac18\|Wb\|_2^2 .
\]
Its expectation is at least $(c_0\lambda/2-C^2\lambda^2/8)V_n$, positive for small enough $\lambda$. The same comparison holds for randomized predictors by averaging. This lower bound concerns the enlarged time-coordinate game. The network decomposition imposes additional energy and realizability restrictions. Under the specified renewal law the labels are also dependent, so the argument does not give a matching regret lower bound for the original problem.

\subsection{Compression for power laws}
For $\alpha=0$ take just the constant sequence. For fixed $\alpha>0$ the following elementary approximation suffices. With $m=O_\alpha(\log^2(2n))$ there are positive $c_j$ and $0\le\lambda_j\le1$ such that
\begin{equation}\label{eq:bank}
 \left|(1+r)^{-\alpha}-\sum_{j=1}^m c_j\lambda_j^r\right|\le(2n)^{-5},
 \qquad 0\le r<n.
\end{equation}
For completeness, represent the kernel as the integral of $e^{-rx}$ under the gamma probability density $x^{\alpha-1}e^{-x}/\Gamma(\alpha)$. Use the first interval $[0,1/n]$, then successive doublings up to the first endpoint past $L=10\log(2n)$, and one last infinite interval. On each finite interval match moments through degree $M=\lceil C\log(2n)\rceil$ with at most $M+2$ positive atoms, by the convex hull theorem applied to the vector of powers on its compact closure. On the last interval move all mass to the left endpoint. This is exact for $r=0$. For $r\ge1$ intervals starting at $a$ with $ra\ge L$ incur error at most $2e^{-L}$ times their mass. On all other finite intervals $rx\le2L$ and the Taylor remainder at zero is bounded by $(2L)^{M+1}/(M+1)!$. A sufficiently large absolute $C$ gives \eqref{eq:bank} after summing over masses and taking $\lambda_j=e^{-x_j}$. This is an existence argument for precomputed coefficients. See \cite{exp} for constructive exponential approximation methods.

Normalize the approximating rows to obtain $\widetilde W$. Each row differs in $\ell^1$ by at most $2n(2n)^{-5}$ since the true normalizer is at least one. Use $\widetilde W$ both in the histogram and the time features of the learner. The same comparator coefficients still work by boundedness of $b_{i,s}$ and $L_s$, increasing the prediction box by a fixed constant. Their total incurred approximation error is $O(1)$, and $\sum_{t,i}\widetilde W_{ti}^2\le V_n+O(1)$. Thus the regret proof still compares to the \emph{original} stack.

\smallhead{State update.}
For a time column in the expansion let $p_{t,j}(i)=\ind_{\{i\le t\}}\lambda_j^{t-i}$. Let $P_t$ consist of the unchanged intercept and histogram basis vectors followed by these $m$ columns on the time coordinates. The approximate feature is $P_t x$ with last $m$ coefficients $c_j$ divided by the approximate row normalizer. Both that normalizer and the weighted symbol counts use ordinary exponential recursions. Store only $D=P_t^\T c$ and $J=P_t^\T A^{-1}P_t$ per state. Initially the static block of $J$ is identity, all other entries and $D$ zero. Before each prediction, in every state use
\[
 D\gets\Lambda D,\qquad J\gets\Lambda J\Lambda+ee^\T,
 \qquad\Lambda=\diag(1,\ldots,1,\lambda_1,\ldots,\lambda_m),
\]
where $e$ is one on the $m$ time columns and zero elsewhere. Indeed the newly added time coordinate is an untouched identity direction in $A^{-1}$, with zero coefficient in $c$. For the active state put $w=Jx$, $b=x^\T w$ and clip $D^\T x$ to obtain $z$. After the label, update
\[
 D\gets D+\left(\frac{z-D^\T x}{b}-\frac{g}{1+\gamma b}\right)w,\qquad
 J\gets J-\frac{\gamma ww^\T}{1+\gamma b}.
\]
These are exactly the projections of the full updates by the rank-one inverse formula. No inverse of $J$ is needed even if the exponential columns are dependent. Fixed alphabet size gives the claimed $O(\log^4(2n))$ space and per-row arithmetic, completing Theorem~\ref{th:online}. This is a real-arithmetic result with scalar logistic evaluation. It does not bound precision or preprocessing time. In exact arithmetic $J$ stays positive semidefinite and $b$ is at least $(1+\gamma\sum_{i<t}\|v_i\|_2^2)^{-1}$ by the intercept coordinate and the full metric bound. The subtraction in the update can lose small eigenvalues in floating point. The expansion columns may also be nearly dependent. The lower bound on $b$ alone does not control the accumulation of rounding errors.

\section{A qualitative limit without a mixing rate}
The quantitative estimates used deterministic shared prior rows. For a weaker impossibility result we can relax both this restriction and the source model.

\begin{proposition}\label{p:erg}
Let $(s_t,Y_t)$ be stationary ergodic on a finite state space with binary labels. Permit different monotone prior rows at every layer, possibly depending on the observed inputs, with largest entry at most a deterministic envelope $\eta_t\to0$. Keep the bounds of \eqref{eq:layer}. Almost surely, the best retrospective average log likelihood has limsup at most $-H(Y_t\mid s_t)$. If the true state table is realizable the limit equals that value.
\end{proposition}
\begin{proof}
On a two-sided stationary extension let $U_{t,M}$ be the supremum of the $\ell^1$ deviations from the stationary state law over all empirical suffixes of length at least $M$ ending at $t$. The backward ergodic theorem gives $U_{t,M}\to0$ almost surely as $M\to\infty$ for fixed $t$. These variables are bounded by two. In the uniform-suffix mixture of Lemma~\ref{lem:mon}, the mass on lengths shorter than $M$ is at most $M\eta_t$ since each puts at least $1/M$ weight on the present. Every layer's histogram deviation is therefore bounded by $U_{t,M}+2M\eta_t$. For fixed $M$ the limsup of the average of the squares of these bounds is at most $\E U_{0,M}^2$ by ergodicity. Taking $M\to\infty$ gives zero on a common probability-one event.

The initial energy argument in Lemma~\ref{lem:split} only needs the maximal inequality at each layer and a common bound on histogram deviations. It gives $o(n)$ squared distance of the logits from their homogeneous state table, uniformly over all readers. Cauchy--Schwarz and the Lipschitz log likelihood give an $o(n)$ difference in total log likelihood. The optimal retrospective table attains minus the empirical conditional entropy per row, which converges to minus the true conditional entropy on a finite alphabet. Realizability supplies the matching lower bound.
\end{proof}

\subsection{A power-law renewal example}
For a separate source take the interarrival survival probabilities $\Pr(\tau>j)=(1+j)^{-\beta}$ for $j\ge0$ and $\beta>1$. Its finite mean gives a stationary renewal law. The hazard $h(a)=1-((a+1)/(a+2))^\beta$ strictly decreases with age. The previous periodic coupling is no longer available. On the all-zero suffix, however, the age $a\ge d$ determines the next-bit probability $h(a)$. In the oldest-bit list the last renewal then lies at lag $a-d+1$. Given age $a$, the expected uncentered average is
\[
 \sum_{j\ge0}w_t(a-d+1+j)u_j,
\]
where $u_j$ is the renewal probability $j$ steps back from a renewal, with $u_0=1$ and weights extended by zero. This expression decreases with age, and its difference between ages $d$ and $d+1$ is at least $w_t(1)-w_t(2)$. The same comparison for the hyperbolic tangent holds up to a constant by coupling the preceding gaps. The covariance formula with two independent conditional ages gives a positive linear term at least $c(w_t(1)-w_t(2))$. For a power-law prior of fixed exponent $\alpha>0$ and $t\ge3$ this is at least $c_\alpha w_t(0)$.

Write $U_n=\sum_t\E F_t^2$ for this source. The same fixed-head calculation, optimizing the readout multiplier within its budget, gives
\[
 G_n(W)\ge c\min\{S_n,S_n^2/U_n\}
\]
for large $n$, with the second term interpreted as infinite when $U_n=0$. In particular, the comparable-weight argument here uses local decay. A separate estimate on $U_n$ is necessary for a rate in terms of the two exponents. The qualitative result above applies when the largest weights vanish.

\section{Finite checks and limitations}
We check the lower-bound witness and the compressed update separately. Neither experiment computes the supremum over networks.

\smallhead{A known source.}
Take $p=2,d=1,l=0.15,h=0.7$ and $\epsilon=0.1$ in Section~\ref{sec:lower}. Use 256 independent simulated sequences of length 32,768 in stationarity with NumPy's default generator seeded at 57942. The probability of phase zero at initialization is $1/(2-l)$. At each step use the true conditional mean of the label given the phase to evaluate the expected log gain of the fixed head conditional on the current history. Simulate the next label to advance the process. This removes the immediate label noise and preserves the expectation of the sum. Reuse each sequence across exponents. Table~\ref{tab:finite} reports the sample mean and its standard error across independent sequences.

\begin{table}[ht]
\centering\small
\caption{Fixed-head gain over the known one-bit predictor, in total nats per sequence. The last column divides by $S_n$ and rescales by a thousand.}\label{tab:finite}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$\alpha$ & $S_n$ & $V_n$ & Gain & Std.\ error & $10^3\,\mathrm{Gain}/S_n$\\
\midrule
0    & 10.97    & 10.97   & 0.0228 & 0.0010 & 2.080\\
0.25 & 38.54    & 11.76   & 0.0771 & 0.0010 & 1.999\\
0.50 & 184.66   & 18.25   & 0.3347 & 0.0013 & 1.812\\
0.75 & 900.93   & 76.84   & 1.4399 & 0.0029 & 1.598\\
1    & 3331.18  & 569.16  & 4.6074 & 0.0079 & 1.383\\
1.50 & 12651.77 & 5873.01 &12.3355 & 0.0254 & 0.975\\
\bottomrule
\end{tabular}
\end{table}

All six effects are positive. They can be small even in aggregate. For instance, the harmonic profile earns under five nats over 32,768 predictions in this example. The order result does not guarantee a large practical advantage.

\smallhead{Independent implementation check.}
Use 256 predictions on fair binary inputs from seed 80 with the same exponents, a logit box of radius 2 and $\gamma=0.04$. Use the frequency of one as the sole histogram coordinate, since the other frequency is redundant with the intercept. For this test use a numerical exponential sum via eight-point Gauss--Legendre quadrature on successive intervals of length at most two in log rate. This checks the algebraic update with a concrete approximation, independently of the moment construction in \eqref{eq:bank}. The maximum absolute logit difference between the explicit and compressed updates with the same exponential weights was below $1.1\cdot10^{-15}$. Comparing the compressed rule to the dense rule with exact powers gave a maximum below $2.2\cdot10^{-9}$. Nonzero exponents used 144 to 632 exponential terms. This small test checks equivalence and is too short to demonstrate a storage advantage.

\smallhead{Scope.}
The source has a finite latent phase and the observed state alphabet is fixed. The one-pass bound also applies to other paths via the observed frequency discrepancy, but its expectation need not be small on a nonmixing stream. The gain calculation depends on a deterministic shared prior. If a separate rule could be chosen retrospectively at each row, that choice could encode the label. The estimates also use bounded score ranges and bounded total step. They do not establish analogous rates for unrestricted attention stacks, learned arbitrary position functions, or trained language models. A tight minimax counterpart to the online upper bound on a suitably specified source class remains open.

\end{document}